\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.92in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Free-boundary FK loops in a square from whole-plane convergence},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, free boundary conditions, conformal loop ensemble, total variation, boundary contacts}}

\newcommand{\D}{\mathbb D}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\CLE}{\mathrm{CLE}}

\newcommand{\FK}{\phi}

\newcommand{\cl}{\overline}

\title{\bfseries Free-boundary FK loops in a square\\from whole-plane convergence}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 24, 2026. Version 3\\[4pt]\small\url{https://doi.org/10.5281/zenodo.25593861}}
\begin{document}
\maketitle

\begin{abstract}
For the critical square-lattice random-cluster model with $q=3$ and free boundary conditions on the standard square, we derive convergence to nested $\mathrm{CLE}_{24/5}$ from a theorem on the loops in the whole plane, which is contained in a recent preprint of OpenAI. This theorem is not yet refereed, and a public audit disputes its proof. We take it as given. A later paper of the author proves a more general result from the same theorem. The loops meeting the boundary and the remaining loops converge jointly. A comparison for nested free domains bounds the total variation distance on all edges in a compact interior square by a ratio of circuit probabilities. Applying it to two domains cut from the plane gives agreement of interior strands in a coupling. A three-arm estimate along a free side excludes repeated boundary visits, and the directions of the interior excursions determine how to assemble the complete loops.
\end{abstract}

\section{Which loops reach the boundary?}

Let $Q=(-1,1)^2$, $Q_t=tQ$, $K_t=\cl Q_t$. On the graph
$\{0,\ldots,N\}^2$ take the free random-cluster measure with cluster weight
$q=3$ and edge probability $p_c=\sqrt3/(1+\sqrt3)$. All edges, including
those along the sides, are random. Recenter and use mesh $\delta=2/N$.
Draw the boundaries of the thickened primal clusters as in
Köhler-Schindler and Lehmkuehler \cite[\S2.4]{ksl}. Mark the outer
boundary of each cluster containing a vertex of the square perimeter.
Write $\mathcal B_N$ for these loops and $\mathcal I_N$ for all remaining
loops.

For clarity, place ports at the side midpoints of each diamond whose
diagonals are a primal edge and its dual. For a horizontal primal edge
pair the ports horizontally if open and vertically if closed. Rotate
the rule for vertical edges. A triangle along the open dual wall has a
single connection, called a \emph{cap}, parallel to the side a quarter
mesh outside the primal square. There are two at a corner vertex.
A cap is accessible from outside, so precisely the marked contours use
caps, even for isolated vertices. We orient strands with the primal
bank on their left. Marked contours then have positive orientation.
The loop drawing agrees up to $O(\delta)$ in order with that of
\cite[\S2.1]{oai}.

Loops are continuous traversals of a circle, up to reparametrization
and reversal. Use the infimum uniform distance over circle homeomorphisms,
identifying zero distances and suppressing constant pauses. For collections
use partial matchings, minimizing the maximum of twice the matched loop
distances and the diameters of the unmatched loops on either side.
Discard constants and retain multiplicities. Only finitely many loops
exceed each positive diameter cutoff. See \cite[\S2.3]{ksl} and
\cite[\S1.2]{oai}.

\begin{theorem}[Free square, given the inputs of Section~\ref{sec:status}]\label{square}
Use the ordered whole-plane loop convergence of \cite[Theorem 1.1(ii)]{oai}
and the nested CLE properties specified below. Let $\Gamma$ be nested
$\CLE_{24/5}$ in $Q$, with $\mathcal B$ its loops meeting $\partial Q$
and $\mathcal I$ all its other loops. Then
\[
      (\mathcal B_N,\mathcal I_N)
      \ \Longrightarrow\  (\mathcal B,\mathcal I)
\]
in the product matching topology.
\end{theorem}

This is the standard-square case at $q=3$ of \cite[Conjecture 2.8]{ksl}.
Corollary 5 of \cite{side} gives this conclusion under a coupling
hypothesis on the square. We remove that hypothesis. In particular, the
argument below requires neither convergence of a finite-square exploration
nor joint convergence of the plane loops with their primal and dual types.
General Jordan approximations remain outside the theorem. They are treated
in a later paper~\cite[Theorem~1]{Jordan}, for all $1\le q<4$ and all
bounded Jordan domains. That theorem contains the present one. It rests on
the same preprint.

The first issue is the effect of changing the domain. See also
\cite[p.~4]{hm} for this issue in the study of universality. We compare
the free square to two domains cut from the plane, by bounding the
likelihood on an entire compact edge set by one ratio of circuit
probabilities. This lets us match even the interior portions of large
loops that leave that compact set.

The second issue is how those portions fit together. Different ensembles
can share the same undirected excursions, as in the true and false loops
of \cite[Proposition 7.1(iii)]{msw} and \cite[Figure 2]{ksl}. Compare
also the reconstruction from oriented arcs of an FK-Ising exploration
tree in \cite[\S3.5]{ks}. We carry the directions through the coupling,
match occurrences at multiple points and recover the loops by ordering
the gaps between boundary contacts.

\subsection{What the results rest on}\label{sec:status}

Theorem~\ref{square} is derived from Theorem~1.1(ii) of the OpenAI
preprint~\cite{oai}, which has not been refereed. We take it as given. A
public audit~\cite{Jardine}, carried out with AI agents, concludes that the
main theorem of~\cite{oai} is not established by the proof as written. It
rates this finding critical, and reports that three further AI checks tried
to refute it and did not. The objection concerns the power saving in (9.7)
of~\cite{oai} (Section~9.3 there, Section~7.3 in the numbering of the
audit), which is used to estimate mixed second differences of a certain
function. According to the audit, its derivation never uses the
differences. The same argument would then also bound the function itself,
which contradicts other statements of~\cite{oai}. AI readers examined
this objection for us. The first two agreed with the audit. The later ones
did not, and neither do we. The function
contains two insertions, each of which is a sum over the position of a
marked step on a lattice path. After taking differences only finitely many
positions remain, and an insertion then costs only a constant. For the
function itself the number of positions is of the order of the inverse mesh
size, and in the copies which are reflected an odd number of times the text
gives no bound for this sum. So the argument, as written, does not give a
power saving for the function itself. The estimate~(9.7) is
derived in our note~\cite[Sections~3--5]{Saving} from other statements
of~\cite{oai}, which the note does not prove, and Section~6 of the note answers
the objection. The points in the proof of Theorem~1.1(ii) of~\cite{oai} for
which we found that a repair is needed are listed in Section~8 of the note. The
list need not be complete. See
also~\cite[Section~1.1]{Jordan}. The estimate is disputed, and
Theorem~\ref{square} depends on it. AI tools also
checked the whole proof of Theorem~1.1(ii) in~\cite{oai}, taking the published
results used there for granted. They found several points that need repairs,
none of which, in our view, affects the statement. These checks were
made by AI tools only, and they do not replace peer review.

Theorem~\ref{square} also uses the properties of nested CLE listed below.
They are published, except for one description of the exploration, which we
quote from the preprint~\cite{amy} and from~\cite[\S15]{oai}. For the
visits to the boundary we use estimates on the lattice
from~\cite[Lemma~2, Theorem~3 and the proof of Lemma~4]{side}, a preprint
of the author that has not been refereed. These do not use the coupling
hypothesis of that paper or the theorem of~\cite{oai}. From~\cite{mix},
also an unrefereed preprint of the author, we use only arguments, not the
results.

Lemmas~\ref{ratio} and~\ref{three} do not depend on~\cite{oai} or on
another unrefereed theorem. Lemma~\ref{unique} uses the estimates
of~\cite{side}, but not the theorem of~\cite{oai}. That theorem enters
in~\eqref{average}. The agreement on compact sets in Section~\ref{cut} and
the results of the last two sections depend on it. Two arguments
from~\cite[Lemmas~2.3 and~15.1]{oai} are repeated in the proofs. They do
not use the convergence theorem.

\paragraph{Change since version 2.}
Version~2 of December 23, 2026 said that~\cite{Saving} writes out the
estimate~(9.7) and lists the points in the proof of~\cite{oai} that need
repairs. That note derives the estimate from other statements of~\cite{oai},
which it does not prove. Its list concerns the proof of Theorem~1.1(ii)
of~\cite{oai} only and need not be complete. The text above now says so. Nothing else has changed.

\paragraph{Change since version 1.}
Version~1 of December 15, 2026 named the preprint~\cite{oai} as its input,
but it did not say that it is not refereed or that its proof is disputed.
The abstract, this section and the heading of Theorem~\ref{square} now say
so. The references \cite{Jardine,Jordan,Saving} are new, and the data of some
other references are updated. The theorem and its proof are the same.

\subsection{Continuum inputs}
We use the following conventions and properties of nested CLE.
The full-plane ensemble is locally finite at positive cutoffs in the
spherical metric. At a fixed interior target the trace avoids the target,
and surrounding loops, detected by nonzero winding, form a chain extending
to arbitrarily small and large scales in the plane. For two ordered members
the inner has a trace point strictly inside the target component of the
outer. We use these facts simultaneously for countably many targets,
as in \cite{mix}. The chain order is stable under ordered matching at
such a realization. Indeed winding is stable, and a compact path from
the target to an interior trace witness preserves the order even for
touching limits.

We use conformal covariance and recursive sampling in complementary
components, with the ordered loops and their multiplicities. A loop in
a component may touch its boundary and is assigned by a trace point
in the open component. We use continuous boundary values of maps from
a reference disc or square to these components, whose boundaries are
locally connected. We require the full component law in
\cite[\S2.3 and Lemma 2.9]{gmq}, as detailed in Section~\ref{cut}.
Every positive canonical loop has a nonzero winding witness about an
interior point and is not the entire perimeter, as in the exploration
around a dense set of targets
\cite[\S2.2.1]{amy}, \cite[\S15]{oai}. We use the canonical boundary
uniqueness stated in \cite[Remark 2.13]{ksl}: a boundary point is
visited at most once in total, counting all loops and times.
We prove the corresponding uniqueness separately for subsequential
limits of the discrete square.

Here are two consequences for the canonical ensemble. No loop covers
the perimeter, since uniqueness would make its compact set of boundary
times homeomorphic to a circle and hence the entire parameter circle.
In the compactified half-plane, dilation invariance makes the probability
that some loop contains $[-R,R]$ independent of $R$. The events decrease,
and uniqueness at zero would force a common loop covering the entire
perimeter on their intersection. Thus this probability is zero. Translating
and taking countably many intervals excludes all boundary travel.
Also a later generation cannot touch the wall. At a wall point off the
parent trace the parent has winding zero in a neighborhood by accessibility
from outside. Thus a descendant reaching the wall would share a contact
with its parent.

\section{A comparison on all interior edges}

\begin{lemma}\label{ratio}
Let $A\subset B$ be finite square lattice subgraphs with free laws
$\mu,\nu$ at the same $0<p<1$, $q\ge1$. Let $K$ be a solid closed
square with a collar in $A$. Suppose that for every simple circuit
of $A$ strictly enclosing $K$, $A$ contains every lattice edge whose
relative interior lies strictly inside the circuit, including the
edges from circuit vertices into the interior. Let $C_A,C_B$ denote
existence of a simple open circuit strictly enclosing $K$ in the indicated
graph. If $\mu(C_A)>0$, for any set $F$ of edges in $K$,
\[
 1+\|\nu_F-\mu_F\|_{\rm TV}
 \ \le\ \max_\xi\frac{\nu_F(\xi)}{\mu_F(\xi)}
 \ \le\ \frac{\nu(C_B)}{\mu(C_A)} .
\]
Total variation is the supremum over events.
\end{lemma}

\begin{proof}
The first inequality follows by integrating the positive part of the
density minus one. As in \cite[Lemma 2.3]{oai}, the maximum occurs on
$H$, the all-open configuration on $F$. Indeed comparison at two patterns
differing on one edge reduces to comparison of conditional open odds.
Deleting and contracting the other specified edges identically preserves
free domain monotonicity. The laws given $H$ are ordered as well.

For an enclosing circuit $\gamma$ in $A$ let $O_\gamma$ be the event
that all its edges are open. Conditional on this event the full interior
has the same wired law in both graphs. Consequently
\[
 \frac{\nu(O_\gamma)}{\mu(O_\gamma)}
 =\frac{\nu(H)}{\mu(H)}
   \frac{\nu(O_\gamma\mid H)}{\mu(O_\gamma\mid H)}
 \ \ge\ \frac{\nu(H)}{\mu(H)} .
\]
Use the innermost enclosing open circuit among those of $A$. To check
locality, two enclosing circuits have in their union an enclosing
circuit whose filling is contained in both fillings. For disjoint
boundaries take the inner. Otherwise follow the boundary of the face
of the connected union containing $K$. Its walk lies in both closed
fillings and has nonzero index about $K$, as is seen by perturbing
toward the face. Decomposing the walk gives a simple enclosing cycle.
Thus if a candidate is not inside every other candidate there is a
strictly smaller one in its own filling. This proves uniqueness and
makes the innermost test measurable from the circuit and its inside.

Given $O_\gamma$, the probability of this further test is common to
both laws by the filling assumption. Multiply the comparison by the
corresponding masses and sum over the disjoint innermost choices.
This gives $\nu(C_A)\ge\mu(C_A)\nu(H)/\mu(H)$. Finally $C_A\subset C_B$.
\end{proof}

\section{Two domains taken from the plane}\label{cut}

Fix $0<t<a<b$. In the critical full plane choose the outermost loop
$L$ around zero contained in $Q_b$ and keep the sample on
\[
 G(a,b)=\{m(L)>a\},\qquad
 m(\lambda)=\min_{z\in\lambda}\|z\|_\infty .
\]
In the lattice drawing allow the usual bounded tile rounding and a
center shift of at most one mesh. For fixed $a,b$ the limiting lower
probability is positive. Use an open primal circuit and an enclosing
open dual circuit in two separate thinner square annuli strictly between
$a$ and $b$. The rectangle estimates of \cite[Theorem 1.2]{dmt}
give positive costs by conditioning outside each annulus, using positive
association within each circuit construction. An intervening interface
surrounds $K_a$, and taking the outermost eligible loop preserves this.
Compare the random-domain argument of \cite{mix}.

\subsection{The discrete conditional law}

The test is determined by the cut and its exterior. If $L$ has primal
inner bank, interchange primal and dual and translate the grid back
by a half mesh in each coordinate. Otherwise leave the sample alone.
At the self-dual point this exterior-measurable choice gives in both
cases a dual inner bank and a free FK law on the interior graph $A_L$
of unvisited primal edges. Indeed the cut supplies an actual dual wall.
An open edge visited at its midpoint by the cut has both endpoints
on the exterior primal bank. Unvisited interior edges cannot leave.
The domain Markov property gives the asserted law, as in \cite{mix}.
The untyped drawing has moved by $O(\delta)$. The graph contains
$K_{a-O(\delta)}$ in lattice units of the scaled drawing and lies
in $K_{b+O(\delta)}$. It satisfies the filling condition of Lemma~\ref{ratio},
since neither the cut nor its exterior can enter a simple circuit of
interior edges. The local ports on any compact clear of the cut retain
the actual switches, directed primal-left in the converted coordinates.

Write $L'$ for the next inner loop surrounding the same center.
For $K=K_t$ there is an absolute tile allowance $c$ such that
\begin{equation}\label{sandwich}
 \{m(L')>t+c\delta\}\ \subset\ C_{A_L}\
 \subset\ \{m(L')\ge t-c\delta\}.
\end{equation}
Events involving $L'$ require its existence. Indeed $L'$ has primal
inner bank by alternation. Its adjacent walk of open edges follows it
within a bounded number of tiles, with the same winding off $K$ on the
left event. The walk contains a simple enclosing circuit. Conversely
the outer contour of the cluster of an enclosing circuit in $A_L$ is
strictly inside $L$ and encloses the circuit. The outermost surrounding
descendant encloses at least this much. The circuit test has no artificial
outer cutoff within $A_L$.

\subsection{The continuum cut and the common limit}

In the plane CLE start the origin branch at deterministic time zero
and use the first completed positive full turn after that time
\cite[Lemma 2.9]{gmq}. Dilate the sample by a deterministic integer
$M$. The origin component of the completed loop contains $K_{2b}$
with probability tending to one by openness at zero and scale invariance.
Given this enclosing loop and its exterior, use the nested CLE law in
that component. On this good event no prior ancestor can be selected.
Reveal ordinary generations along the origin chain, stopping at the
first origin loop contained in $Q_b$. Then test $m(L)>a$. Both tests
are measurable by this generation, so recursive sampling leaves in
the open origin component $D$ of $L$ a nested CLE. One can perform
the generation search in a reference square, since $K_b$ is compact
in the large component. The exceptional probability vanishes for
bounded tests as $M\to\infty$. This separates the branch stopping time
from the subsequent geometric selection by generation.

In particular, given selection and $L$, all remaining loops with a
trace point in $D$ have the law of the images of $\Gamma$ under the
normalized map $f:Q\to D$ fixing zero with positive derivative. This
includes the boundary values and all traversals. Earlier loops have
no point in $D$. The statement about the complete collection is needed
below even for loops that do not surround zero.

We take the plane convergence of \cite[Theorem 1.1(ii)]{oai} as given.
At generic thresholds ordered plane matching yields convergence of
the selection, the selected loop and the indicator of the test on $L'$
in \eqref{sandwich}. For the last test one need only detect a surrounding
descendant enclosing $K_t$. There are finitely many relevant loops above
a fixed cutoff, winding and chain order are stable, and reverse matching
excludes extra candidates. Threshold equalities can be discarded by
countability and Fubini. Hence, averaging over the conditioned lattice cut,
\begin{equation}\label{average}
 \lim_{N\to\infty}\EE\,\FK^0_{A_L}(C_{A_L})
   =\PP_{\rm plane}\{m(L')>t\mid G(a,b)\}.
\end{equation}

Use the collars $(1-2s,1-s)$ and $(1+s,1+2s)$ with $s$ decreasing to
zero through a generic sequence. In both cases $Q_a\subset D\subset Q_b$.
By kernel convergence the normalized maps from $Q$ to these domains
and their inverses tend to the identity on compacta, uniformly over
the choices. The right side of \eqref{average} tests whether $K_t$ lies
in the origin component of the first surrounding CLE loop in $D$.
In $Q$ its preimage lies between $K_{t-o(1)}$ and $K_{t+o(1)}$.
Thus both averages have the same limit at every continuity radius
of the minimum of the first canonical surrounding loop. Choose such
$t$ tending to 1, avoiding the countably many exceptional tests above.

\subsection{Agreement on compact sets}

Sample the two cuts separately. For small fixed $s$ and fine mesh the
converted graphs satisfy $A^-\subset S_N\subset A^+$, with $S_N$ the
standard square. Their three free circuit probabilities are ordered
and bounded below by $c_t>0$ by an intermediate RSW circuit. Thus
Lemma~\ref{ratio} bounds the expected total variation on all edges in
$K_t$, between either conditional law and the square law, by
\[
 c_t^{-1}\left(\EE\,\FK^0_{A^+}(C_{A^+})
              -\EE\,\FK^0_{A^-}(C_{A^-})\right).
\]
This vanishes in the iterated limit, mesh first. A maximal coupling
given the cut gives exact agreement on the compact with probability
tending to one. The marginal of the square is free for every cut.
The two domains are used in the estimate. For the subsequent coupling
it suffices to keep one.

\section{Boundary visits in the free square}\label{wall}

\subsection{Tightness and detection of contacts}

We recall the passage count of \cite[Lemma 15.1]{oai}. Take a vertical
band across the entire square with its vertical sides in the interior
range of horizontal coordinates. Extend to the dual wall above and
below. Disjoint medial passages across the width give disjoint proper
crosscuts by trimming. Along each, the primal bank gives an actual
walk within a bounded number of mesh lengths, also at caps. Crop
these walks to a fixed narrower full-height band with clearance on both
sides. Each cropped walk lies in a strip adjacent to its own crosscut.
Indeed along the trimmed segment the local corner access from the
curve to its bank avoids every resolved strand and stays clear of the
two original vertical sides. The primal graph stays inside the horizontal
walls. Each strip can serve at most two passages, and walks in different
strips cannot communicate inside the narrower band.

The expected number of actual crossing components of the latter
rectangle is bounded. To see this, expose successive components from
a starting side. After a crossing component has been removed the
remaining graph has induced boundary data dominated for actual
crossings by the restriction of the fully wired rectangle. The wired
RSW upper bound is strictly below one \cite[Theorem 1.2]{dmt}, so
iteration gives a geometric tail. See also the proof of
\cite[Theorem 1]{side}. This bounds the expected number of passages.
The horizontal version follows by rotation.

For any positive displacement a finite family of such bands detects
every arc making that displacement, by projecting on the coordinates.
The counts bound both the number of loops above each cutoff and the
number of disjoint arcs of a prescribed displacement. These bounds give
tightness. More explicitly, impose deterministic bounds at dyadic
cutoffs with summable error probabilities. In each loop subdivide at
successive first displacements of the next size within each preceding
subarc, and split once more if needed. Give each child equal time
within its parent. At each fixed level the number of pieces is bounded,
their parameter lengths are bounded below, and the oscillation bounds
tend to zero with the level. Equicontinuity, a diagonal extraction in
decreasing diameter order and the small unmatched tail give compactness.
Binary marks may be retained throughout.

Consider a subsequential limit with its matched positive loops. We
use the following consequence of \cite[Lemma 2, Theorem 3 and the proof
of Lemma 4]{side} before any identification of the law.
Almost surely no positive limit loop visits a prescribed boundary
point. This excludes the corners and, by a countable dense set, every
nonconstant interval of travel on the perimeter. Moreover, along a
further joint realization the closed sets of cap times in aligned
parametrizations converge to the full sets of wall times.

For the last assertion, include the closed sets in the compact
Hausdorff space with the empty set isolated. A limit of cap times is
a wall time. Conversely, a missing wall time would have a neighborhood
free of caps along the subsequence. With pauses removed, the curve
makes a positive displacement on both sides of the time. Choose a
trimmed side interval and a smaller displacement from a countable
list. For every small distance threshold the approximants then have
a near visit with two disjoint cap-free arms to that displacement.
The probability tends to zero as the threshold decreases by
\cite[Theorem 3]{side}. This proves the assertion simultaneously
at all wall times. In particular the discrete marks converge to the
wall indicators, and an approximant to a wall loop is positively
oriented in primal-left traversal.

\subsection{A uniform event along a side}

Measure heights in lattice units from the deterministic bottom dual
wall. Dual row zero lies on the wall and the bottom primal row has
height $1/2$. For geometric separation extend each bottom primal
vertex down to the wall by a vertical stub, which meets no dual edge
except the horizontal wall edge. Work in a window of width comparable
to $H$ with horizontal buffers of order $H$ inside a wider rectangle
clear of the corners. Allow enough vertical space for height $4H$.
All constants may depend on these fixed proportions.

\begin{lemma}\label{three}
For $1\le h\ll H$ the probability of the following event anywhere
in the window is at most $C(h/H)^c$. Two open primal paths from bottom
vertices $l<r$ with $r-l\le h$ reach above $3H$, and a dual-open
path descends from height $2H$ to its first wall hit strictly between
$l$ and $r$, staying at or below $2H$. The paths stay in the window.
\end{lemma}

\begin{proof}
Use the wider dual rectangle $T$ of height $2H$, omitting horizontal
wall edges, and expose its upper half $U$. The number of actual
vertical crossing components of $U$ has bounded mean by the component
argument above. For each, use its vertices on row $2H$ as sources.
Choose the leftmost simple dual-open descent from them in $T$ to row
zero, if one exists, stopping at the first hit.

We spell out the information used, following the exploration in
\cite[Theorem 1]{side}. Join the sources by disjoint auxiliary spokes
to a common point above and the bottom vertices to one below.
Minimize area on the left of the augmented path. A competing excursion
strictly to its left between distinct path vertices, including the
augmented endpoints, would decrease that area. Conversely a path giving
a smaller area would have a left excursion. Thus the upper half, the
path and the edges to its left decide selection. This allows returns
to $U$ and leaves edges on the right below $U$ with the conditional
FK law.

The witnessing descent traverses $U$, so it supplies one of the
labels. The chosen path $p$ for that label is connected to the witness
within $T$ through $U$. Both primal paths, simplified and with stubs,
are barriers. Indeed truncate them at a common level above $2H$
in the taller rectangle. Relative to each of the two crosscuts the
connected dual paths meet the bottom on the same side. Thus the
chosen hit $x$ is between $l$ and $r$ and the descent stays within
the buffers. From now on we test the chosen label without conditioning
on the existence of any primal witnesses.

For $s=4h,16h,\ldots$ with $2s$ smaller than $H$ and the buffer, form a
three-rectangle region centered at $(x,0)$. Its legs have offsets
$[-2s,-s]$ and $[s,2s]$ and height $2s$, and its bridge has offsets
$[-2s,2s]$ and heights $[s,2s]$. Under the free dual law there,
RSW and positive association give a bottom-to-bottom open connection
between the legs with probability at least $c_0>0$. It must meet $p$.
From the right leg up to first contact this test uses only the part
reachable from that leg after deleting $p$, with the attachment edges
to $p$. This part lies to the right and is fresh. The conditional
law there dominates the restriction of the free comparison for this
connection. Indeed omitted edges of the comparison can provide
connections only through vertices of $p$, already actually joined,
and fixed bottom edges can only help. The same bound holds after
earlier disjoint tests.

Trim such a right attachment at its last bottom contact and first
contact with $p$, and erase loops. Together with $p$ back to $x$ it
makes a dual crosscut below or at height $2H$ from $x$ to
$[x+s,x+2s]$ with no other wall contacts. It blocks the right primal
path starting in $(x,x+h]$. Thus all tests must fail. Iterating the
conditional bound and summing over the labels of bounded expected
count proves the lemma.
\end{proof}

\begin{lemma}\label{unique}
Almost surely each wall point of the subsequential limit has at most
one visit in total, counting distinct times on the same loop as well.
\end{lemma}

\begin{proof}
Two visits would give disjoint time windows about them with interior
visits arbitrarily near on both sides. Choose the windows in a common
buffered horizontal range, rotating the picture as necessary. Then
choose a small positive macroscopic height so that in each time window
both outgoing parts reach four times that height. The choices can
be taken from a countable list. Cap-time convergence gives distinct
nearby caps with this property in the approximants, at horizontal
separation negligible compared with the lattice height $H$ corresponding
to the chosen height.

Follow the right-going arm at the left cap midpoint and the left-going
arm at the right one to their first hits of a generic line near $4H$.
Extend their starting midpoints down to the dual wall. These disjoint
crosscuts have primal banks giving paths from the two bottom vertices
to above $3H$. Along the first arm the dual bank faces the intervening
region. At a port on first ascent to height $3H$ its adjacent dual
vertex lies in that region by the short transverse access from the
port. Follow the bank backwards to its first wall hit. It stays below
the top line, cannot cross either medial cut, and can meet the added
extensions only at the bottom. The hit is therefore strictly between
the cap abscissas. Crop at the last visit to height $2H$.
Bounded mesh errors fit the strict height margins. Lemma~\ref{three},
first taking the mesh to zero at a fixed small upper bound for $h/H$
and then sending that bound to zero, excludes this on every chosen
test.
\end{proof}

\section{Preserving order and direction}

We now compare the interior portions of every positive loop, including
those that approach the perimeter. Use an almost sure representation
of the conditioned plane matching at a fixed collar as in
Section~\ref{cut}. Index the canonical loops $b_j$ by decreasing diameter,
with measurable tie breaking. Choose representatives without pauses.
We first describe the matching to the discrete loops on the cut side.

\subsection{A fixed collar}

Let $L_m$ be the discrete selected loops with Jordan interiors $D_m$,
converging in traversal to $L$. Let $D$ be the origin component as
before. Then $D_m$ converges in kernel to $D$ at zero. Compact paths to
zero in $D$ stay inside by winding and convergence of traces, and no
point of $L$ can belong to the kernel. Write $f_m:Q\to D_m$ for the
normalized maps and $g_m=f_m^{-1}$. Then $g_m\to f^{-1}$ locally on $D$.
Fixed small shifts used to align the grid do not affect this argument.

Every plane image $\beta=f\circ b_j$ has an interior trace witness,
since the wall times have empty interior. Its matched discrete loop
$\beta_m$ is inside $L_m$ by this witness and disjointness. Parametrize
in correspondence with $\beta$. We claim
\begin{equation}\label{inverse}
                         g_m\circ\beta_m\ \longrightarrow\ b_j
                 \quad\hbox{uniformly}.
\end{equation}
There is convergence at the dense set of interior times. We give the
equicontinuity argument since the limit component need not be Jordan.

Use the unit disc in place of $Q$ temporarily, writing $g_m$ for the
resulting inverse maps. Connected sets $E_m$ shrinking to $x\in\partial D$
in $D_m$ have images of vanishing diameter. Their images approach the
unit circle uniformly by forward convergence on compact subdiscs.
Choose $r_m\downarrow0$ with $E_m\subset B(x,r_m)$. Let $\ell_m(\rho)$
be the sum of image lengths of the parts of $\partial B(x,\rho)$
in $D_m$. Cauchy--Schwarz and change of variables give
\[
   \int_{r_m}^{\sqrt{r_m}}\ell_m(\rho)^2\,\frac{d\rho}{\rho}
         \le 2\pi\,\mathrm{area}(\D).
\]
Thus some circle has total image length tending to zero. Its image
lies outside the half disc for large $m$. Every radius to the image
of $E_m$ crosses that image of the circle, as is seen by pulling the
radius back to zero. Angular projection outside the half disc has
bounded derivative. The angular image of the connected set therefore
has vanishing length, which together with radial concentration proves
the claim. For a shrinking set tending to an interior point use local
convergence. Apply these two facts to the images under $\beta_m$ of
shrinking time intervals, and return by a fixed homeomorphism of the
closed disc onto the closed square. This proves \eqref{inverse}, and
gives simultaneous disjoint Jordan approximations for finite lists.

\subsection{The orientation of the wall loops}

Orient a canonical wall loop $b_j$ positively using a nonzero winding
witness in $Q$. The pulled-back Jordan approximants have the same
index there by \eqref{inverse}. Mapping forward gives the index at the
image witness, which converges to an interior point off the limiting
trace. Choose a nearby rational planar point $w$ with this index,
avoiding all plane loops. By the first-generation property, $\beta$ is
the first child of $L$ in the chain about $w$.

There can be no intermediate discrete ancestor along a subsequence.
Such an ancestor would also surround $w$, lie in a bounded box and
have diameter bounded below by that of $\beta_m$. Reverse matching
and local finiteness would give a distinct intermediate limit, with
the order preserved by the path witness of Section~1. This limit has
a trace point in $D$ by the same chain property, contradicting the
first-generation assertion in that component. The cut has dual inner
bank in the converted coordinates. Its first child has primal inner
bank, and so the positive parametrization agrees with primal-left
direction. No convergence of the entire coloured nesting tree is
needed.

\subsection{Letting the collars shrink}

From any subsequence of meshes take shrinking collars and a further
subsequence along which the compact agreements and the preceding
matchings hold with summable failure probabilities for the first
finitely many tests at each stage. We detail the joint variables
needed for such a diagonal choice. Keep the following data.
\begin{enumerate}
\item The canonical list, its parametrizations and all its wall
indicators have a fixed joint law, by disintegration using the component
law. For each slot keep the corresponding discrete traversal pulled
back by $g_m$, a success flag and its sign relative to primal-left
direction. Pad missing entries. At fixed collar \eqref{inverse} allows
arbitrarily accurate alignment on each finite list for fine mesh.
\item Keep the free square lists with their marks and diameter tails
and the compact agreement flags. For each compact square of an
exhaustion and each positive rational displacement cutoff, record
also whether any discrete arc there above the cutoff lacks a canonical
match, and the largest index of the matches required.
\end{enumerate}
The latter indices are tight. At fixed collar, for compact squares
strictly inside the collar, the relevant plane loops are among
finitely many macroscopic matches with slack in the cutoff. An interior
trace point assigns each limiting loop to $D$. As the collars shrink,
the inverse map on that compact is close to identity, so two separated
points on the arc force canonical diameter at least half the cutoff,
allowing slack for the mesh. The number of such canonical loops is
tight by their common law.

These countable data are jointly tight by the preceding bounds and
Section~\ref{wall}. Pass to a further subsequence in an almost sure
representation and restore the discrete cuts, interiors and square
configurations by their conditional laws. The discrete normalized maps
and their inverses tend to the identity on compacta by the collar
inclusions. Write $B_{m,j}$ for the resulting physical cut-side
traversals. For each fixed $j$ they are eventually present and distinct.
For $s_m\to s$ on their parameter circle,
\begin{itemize}
\item if $b_j(s)\in Q$, then $B_{m,j}(s_m)\to b_j(s)$,
\item if $B_{m,j}(s_m)$ stays in a compact subset of $Q$, then
$b_j(s)\in Q$ and the same convergence holds.
\end{itemize}
These follow by applying the forward and inverse maps respectively
to the aligned, transformed slots. Sign agreement on wall loops and
actual port agreement on each fixed compact hold eventually. Every
arc of fixed positive displacement in a fixed compact has only finitely
many possible counterpart labels along this realization. On the free
square side write $A_{m,i}\to a_i$ for the aligned positive slots.
Include the cap sets along the further subsequence of Section~\ref{wall}.
This construction uses no uniform convergence of the forward maps
up to the wall.

\section{Matching occurrences and completing the loops}

\subsection{Interior times}

For every pair $i,j$ take the closed graph of pairs of parameter times
where $A_{m,i}$ and $B_{m,j}$ have equal physical positions. Take a
simultaneous Hausdorff subsequence with the empty set isolated and
restrict the limiting graphs to interior times. If one time is interior,
both are, with the same value, by the two compact convergence properties.

The union of the graphs covers all interior times on both sides.
Around such a time take a small closed time interval mapped to a compact
interior patch with two points of positive displacement. This is
possible because there are no pauses. The discrete interval then
follows a common strand, by exact local agreement and the clearance
of the patch. On the cut side the counterpart labels are in a finite
set by the displacement test. On the free square side this follows
from the diameter tails. Extracting times gives a match. The argument
applies to every time on the same realization since the graphs already
converge.

There is only one match for each occurrence. Indeed two proposed
matches at a time are realized along the same subsequence by Hausdorff
convergence. The nearby approximating times on the first circle are
joined by a shrinking interval in an interior patch. This interval is
a single common strand. Thus the other slot is the same and its two
times are joined by an interval with image diameter tending to zero.
Distinct limiting times would give a fixed open interval covered along
a subsequence, hence a constant limiting interval on the second circle.
This is impossible. The reverse argument is identical. This step
distinguishes the separate visits to a double point.

The resulting bijection between the disjoint unions of the open
interior time sets is a homeomorphism. In a small interval mapped
into an interior patch the common discrete strand forces a single
counterpart slot throughout, by approximating any two matches.
Closedness and compactness on that counterpart circle give continuity,
since the limit cannot pair an interior time to a wall time. Apply
the argument also in reverse. Whole interior circles therefore match
whole circles, and open intervals match maximal excursions. For wall
loops the local correspondence is increasing. Indeed three ordered
times on a short interval have approximating triples in the same
cyclic order by the shared directed pairing and primal-left signs.
Their three distinct images retain that order. The directed endpoints
of the excursions follow by continuity.

\subsection{Directed excursions determine their parents}

We finish with a deterministic observation. Both collections have
unique wall occurrences, no wall travel, and simultaneous disjoint
simple approximations for finite lists, positive on wall slots. For
each wall loop its contact set $A$ is compact and nowhere dense on
the perimeter, and the order of its contacts agrees with positive
perimeter order. To see the order, take any finite list of distinct
contacts and approximate by a positive Jordan curve slightly shrunk
into $Q$. Join the listed points by short disjoint spokes toward the
nearby approximating points, stopping at first hit. Every such hit
is in the prescribed parameter neighborhood for fine approximation
by uniqueness and compactness. The orders agree by disjointness in
the intervening annulus. Two loops cannot have interlacing contacts,
since spokes and disjoint approximations would give disjoint crosscuts
joining alternating pairs. The spokes can be chosen in neighborhoods
avoiding the other loop.

An equal-end excursion specifies a one-contact loop. For each other
directed excursion $e$ let $I(e)$ be the open counterclockwise
perimeter interval from its initial to its terminal point. These
intervals are exactly the complementary gaps of its parent's contact
set, also in the two-contact case where both directions occur.
The other excursions of this parent are precisely those giving
\emph{inclusion-maximal intervals disjoint from $I(e)$} among all the
unequal-end excursions. In fact any other loop's contacts are compactly
contained in one gap $J$ of $A$ by noninterlacing. Its internal gaps
are strictly inside $J$ and its one external gap contains the complement
of $J$ with a margin, meeting $I(e)$ even when $J=I(e)$. Thus none
can displace the stated maximal intervals.

This rule recovers each parent and the order of its excursions.
The correspondence on the excursion times is an order isomorphism
of dense subsets of the two parameter circles, hence extends to a
homeomorphism. The values agree everywhere by continuity. We have
recovered all positive loops with multiplicities. Their boundary
indicators agree by the cap-time result. Every subsequence admits
this further subsequence with the same joint law, proving
Theorem~\ref{square}.

\paragraph{AI assistance.}
AI tools were used to develop and check the arguments and to prepare the text.

\end{document}